\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{itemsep=1pt,topsep=3pt}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{claim}[theorem]{Claim}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\lev}{\operatorname{lev}}
\newcommand{\lean}[1]{\texttt{#1}}
\title{Certifying 4-Vertex-Connectivity with $O(\log n)$ Bits}
\hypersetup{pdftitle={Certifying 4-Vertex-Connectivity with O(log n) Bits},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In a proof labelling scheme a prover gives every vertex of a connected graph a label, and every vertex accepts or rejects after it has seen its own label and the labels of its neighbours. We show that $4$-vertex-connectivity can be certified with labels of $O(\log n)$ bits on $n$-vertex graphs. This is optimal up to a constant factor, and it settles the case $k=4$ of an open question on $k$-vertex-connectivity. The previous best bound is $O(\sqrt n\log^{2.5}n)$. The labels are the positions of the vertices in six linear orders for each of four roots. They come from a structural result: every $4$-connected graph has, for every root, four independent spanning trees such that each pair of them has a common topological order, in which one tree is directed towards the root and the other one away from it. The proof uses a known chain decomposition of $4$-connected graphs and a new ordering of its planar pieces. The main theorems are also proved in Lean, with the chain decomposition theorem as the only premise.
\end{abstract}

\section{Introduction}

In a \emph{proof labelling scheme} for a graph property, a prover gives every vertex of a connected $n$-vertex graph $G$ a label. Every vertex sees its own identifier and label and those of its neighbours, and accepts or rejects. If $G$ has the property, some labelling makes all vertices accept. If not, at least one vertex rejects under every labelling. Identifiers are distinct numbers from $[n^{O(1)}]$. Logarithms are to base $2$.

\begin{theorem}\label{thm:main}
$4$-vertex-connectivity has a proof labelling scheme with labels of $24\ceil{\log n}+4\ceil{\log N}=O(\log n)$ bits, for identifiers below $N=n^{O(1)}$: $24$ numbers below $n$ and $4$ identifiers.
\end{theorem}

With the lower bound $\Omega(\log n)$ of~\cite[Theorem~1]{cert} the optimal label size is $\Theta(\log n)$. This answers the case $k=4$ of Open Question~58 of~\cite{bfp}, which asks whether $k$-vertex-connectivity can be certified with $O(\log n)$ bits for any $k\ge4$. Table~\ref{tab} compares the bounds, to our knowledge the best known ones.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Label size in bits for $k$-vertex-connectivity & Previous best bound & This paper\\
\midrule
$k=4$, upper bound & $O(\sqrt n\cdot\log^{2.5}n)$ \cite{cert} & $O(\log n)$\\
$k=4$, lower bound & $\Omega(\log n)$ \cite{cert} & \\
$k\le3$, upper bound & $O(\log n)$ \cite{bfp} & \\
\bottomrule
\end{tabular}
\caption{Certifying $k$-vertex-connectivity of $n$-vertex graphs.}\label{tab}
\end{table}

The scheme is sound for every $k\ge2$, with $k\cdot k(k-1)/2$ numbers and $k$ identifiers per label. Completeness is proved for $k=4$. It rests on the following theorem.

\begin{theorem}\label{thm:trees}
Let $G$ be $4$-connected and $r$ a vertex of $G$. There are four spanning trees $T_1,\dots,T_4$ rooted at $r$ such that for all $s\ne t$ the digraph that contains the edges of $T_s$ directed towards the root and the edges of $T_t$ directed away from the root is acyclic on $V-r$. In particular the trees are independent: the four paths from any vertex to $r$ are internally disjoint.
\end{theorem}

Independent spanning trees for $k=4$ are due to~\cite{cly}. The new part, to our knowledge, is that the trees can be chosen so that each pair has a common topological order. Independent trees from a single acyclic orientation with coloured parent links are studied in~\cite{abhs}. Two prescribed independent trees can need $\Omega(\sqrt n)$ bits to certify~\cite{cert}. The trees here are chosen together with the orders, and the orders are the labels.

\paragraph{Outline.} Section~\ref{sec:scheme} contains the scheme, its soundness, and the reduction of completeness to orders. Section~\ref{sec:levels} recalls the chain decomposition and combines orders on its levels. Section~\ref{sec:sections} orders the planar pieces, and Section~\ref{sec:chains} joins them along chains. Section~\ref{sec:lean} describes the Lean proof of Theorems~\ref{thm:main}, \ref{thm:trees} and~\ref{thm:complete}.

\section{The scheme}\label{sec:scheme}

Let $k\ge2$. Suppose every vertex $v$ has a number $x_{ab}(v)$ for each pair $1\le a<b\le k$. The \emph{region} $R_a(v)$ is the set of vertices $u$ with $x_{ab}(u)>x_{ab}(v)$ for all $b>a$ and $x_{ba}(u)<x_{ba}(v)$ for all $b<a$. We say that $u$ lies on the side of $a$ in each order that involves $a$.
\begin{enumerate}[label=(F\arabic*)]
\item\label{f1} If $u\in R_a(v)$, then $R_a(u)\subseteq R_a(v)$.
\item\label{f2} $R_a(v)\cap R_b(v)=\emptyset$ for $a\ne b$, since the two regions disagree in the order of the pair $\{a,b\}$.
\item\label{f3} $v\notin R_a(v)$.
\end{enumerate}

A \emph{rooted certificate} at $r$ is a choice of numbers such that every $v$ that is neither $r$ nor a neighbour of $r$ has, for each $a$, a neighbour in $R_a(v)$. Such vertices are called \emph{free}.

\paragraph{Label.} The identifiers of $k$ distinct roots $r_1,\dots,r_k$, and the numbers of one rooted certificate for each root.

\paragraph{Verifier at $v$.}
\begin{enumerate}[label=(V\arabic*)]
\item\label{v1} $v$ has at least $k$ neighbours.
\item\label{v2} The $k$ root identifiers are distinct, and every neighbour has the same list.
\item\label{v3} For each $i$, if $v$ is not $r_i$ and no neighbour is $r_i$, then for each $a$ some neighbour lies in $R_a(v)$, in the numbers of root $i$.
\end{enumerate}

\begin{lemma}[soundness]\label{lem:sound}
If all vertices of a connected graph accept, it is $k$-connected.
\end{lemma}

\begin{proof}
All vertices have the same root list. Each listed root occurs in $G$: otherwise every vertex has a neighbour in its region $R_1$, and by \ref{f1} and \ref{f3} the regions $R_1$ along such steps shrink strictly for ever. Let $S$ be a set of fewer than $k$ vertices. Some root $r=r_i$ is not in $S$. Let $v\notin S$. By \ref{f2} the $k$ regions of $v$ are disjoint, so some $R_a(v)$ avoids $S$. Walk from $v$, always to a neighbour in the region with index $a$ of the current vertex, until $r$ or a neighbour of $r$ is reached. By \ref{f1} the walk stays in $R_a(v)$, and it ends since the regions shrink. So $v$ is joined to $r$ in $G-S$, and $G-S$ is connected. By \ref{v1} there are at least $k+1$ vertices.
\end{proof}

\begin{lemma}[pointers]\label{lem:pointers}
Let every free $v$ have neighbours $p_1(v),\dots,p_k(v)$ such that for all $a<b$ the digraph $D_{ab}$ on $V$ with the arcs $v\to p_a(v)$ and $p_b(v)\to v$ is acyclic. Then there is a rooted certificate at $r$ with numbers below $n$.
\end{lemma}

\begin{proof}
Let $x_{ab}(v)$ be the number of vertices $u\ne v$ from which $v$ can be reached in $D_{ab}$. It increases along every arc. So $p_a(v)\in R_a(v)$ for all $a$.
\end{proof}

\begin{theorem}[completeness]\label{thm:complete}
Every $4$-connected graph has a rooted certificate at every vertex $r$, with numbers below $n$.
\end{theorem}

Theorem~\ref{thm:complete} and Lemma~\ref{lem:sound} give Theorem~\ref{thm:main}: a $4$-connected graph has minimum degree at least $4$, so check \ref{v1} passes. Sections~\ref{sec:levels} to~\ref{sec:chains} prove Theorem~\ref{thm:complete}.

\begin{proof}[Proof of Theorem~\ref{thm:trees} from Theorem~\ref{thm:complete}]
For a free $v$ let $p_a(v)$ be a neighbour of $v$ in $R_a(v)$. It is not $r$, as $v$ is not adjacent to $r$. Then $x_{ab}$ increases along every arc of $D_{ab}$, so $D_{ab}$ is acyclic. Take $p_a(v)$ as the parent of $v$ in $T_a$, and $r$ as the parent of its neighbours. By \ref{f1} the inner vertices of the path from $v$ to $r$ in $T_a$ lie in $R_a(v)$, and by \ref{f2} these regions are disjoint.
\end{proof}

\section{Levels}\label{sec:levels}

\begin{lemma}[levels]\label{lem:levels}
Let $\ell$ map $V-r$ to a linear order and let $g,f$ be linear orders of $V-r$. Suppose that for every free $v$
\begin{enumerate}[(1)]
\item $\ell(p_1(v)),\ell(p_2(v))\le\ell(v)\le\ell(p_3(v)),\ell(p_4(v))$;
\item $g(p_1(v))<g(v)<g(p_2(v))$ and $f(p_3(v))<f(v)<f(p_4(v))$;
\item for $a\in\{1,2\}$ and $b\in\{3,4\}$, $D_{ab}$ restricted to any single level is acyclic.
\end{enumerate}
Then all six digraphs $D_{ab}$ are acyclic.
\end{lemma}

\begin{proof}
$D_{12}$ and $D_{34}$ follow $g$ and $f$. For $a\in\{1,2\}$, $b\in\{3,4\}$, no arc of $D_{ab}$ goes to a higher level. A directed cycle therefore stays in one level, against condition (3).
\end{proof}

\paragraph{The decomposition.} Let $G$ be $4$-connected and $r\in V(G)$. By~\cite[Theorem~2.8]{cly} there is a nonseparating chain decomposition $H_1,\dots,H_t$ rooted at $r$. We use its definition~\cite[Definitions~2.1 to~2.7]{cly} as follows. The sets $I(H_i)-r$ partition $V-r$, and $\ell(v)=i$ for $v\in I(H_i)-r$. Write \emph{lower} and \emph{higher} for smaller and larger levels. Each $H_i$ is of one of these types.
\begin{itemize}
\item \emph{Up chain} $v_0B_1v_1\dots B_mv_m$: the ends $v_0\ne v_m$ are lower vertices or $r$, the level consists of the other vertices, and these have no lower neighbours except $v_0$ and $v_m$. $H_1$ is of this type with $v_0=v_m=r$.
\item \emph{Down chain}: the same with lower and higher exchanged, and a vertex of the level is adjacent to $r$ only if $r$ is an end. $H_t$ is of this type with $v_0=v_m=r$.
\item \emph{Elementary}: a single vertex with two neighbours that are lower or $r$, and two that are higher or $r$. The latter exist since the graph induced by $r$ and all vertices of level at least $i$ is $2$-connected~\cite[Definition~2.7~(iv)]{cly}.
\item \emph{Triangle} $\{v_0,v_1,v_2\}$: each $v_t$ has degree $4$, one lower neighbour $X_t$ and one higher neighbour $Y_t$, all distinct and different from $r$.
\end{itemize}

Each chain is an induced subgraph, except that $G$ may contain an edge $v_0v_m$ between its two ends, which is not part of the chain. Its blocks $B_j$ (called pieces in~\cite{cly} for $H_1$ and $H_t$) are single edges or $2$-connected. For a $2$-connected $B_j$ put $I_j=V(B_j)-\{v_{j-1},v_j\}$. There are vertices $x_j,y_j$ outside the chain such that $I_j$ is a component of $G-\{x_j,y_j,v_{j-1},v_j\}$, and the graph induced by $V(B_j)\cup\{x_j,y_j\}$, without the edges $x_jy_j$ and $v_0v_m$, is drawn in a disc with $v_{j-1},x_j,v_j,y_j$ on the boundary in this cyclic order. By $4$-connectivity $x_j$ and $y_j$ have neighbours in $I_j$. So in an up chain they are higher or $r$, and in a down chain they are lower.

\paragraph{Two passes.} First $f$ is built from the top level down. Then $g$ is built from the bottom level up, and may use $f$. Each level is inserted into the order of the levels treated before, whose relative order never changes. We read $f(r)=g(r)=-\infty$. Only neighbours of $r$ see $r$, and they are not free. Vertices that are not free have no pointers. Where no rule below places them in $f$ or $g$, they are inserted anywhere.

\paragraph{Elementary levels.} For a free $v$, $p_1$ and $p_2$ are two lower neighbours and $p_3$ and $p_4$ two higher ones. Insert $v$ between them in $g$ and in $f$.

\paragraph{Triangle levels.} Name the vertices so that $f(Y_0)<f(Y_1),f(Y_2)$. Insert $v_0,v_1,v_2$ in this order directly after $Y_0$ in $f$. Let $\{p,q\}=\{1,2\}$ with $g(X_p)<g(X_q)$, and insert $v_p,v_q$ in this order directly after $X_p$ in $g$. If $g(X_0)>g(v_p)$, insert $v_0$ directly after $v_p$, otherwise directly after $X_0$. The pointers are
\begin{center}\small
\begin{tabular}{@{}lcccc@{}}
\toprule
 & $p_1$ & $p_2$ & $p_3$ & $p_4$\\
\midrule
$v_p$ & $X_p$ & $v_q$ & $v_0$ & $Y_p$\\
$v_q$ & $v_p$ & $X_q$ & $v_0$ & $Y_q$\\
$v_0$, if $g(X_0)>g(v_p)$ & $v_p$ & $X_0$ & $Y_0$ & $v_q$\\
$v_0$, otherwise & $X_0$ & $v_q$ & $Y_0$ & $v_p$\\
\bottomrule
\end{tabular}
\end{center}
Conditions (1) and (2) can be read off. For condition (3), the arcs inside the level are as follows. In $D_{13}$ and $D_{23}$ no arc enters $v_0$, and one arc joins $v_p$ and $v_q$. In the first case $D_{14}$ has $v_q\to v_p$, $v_q\to v_0$, $v_0\to v_p$ and $D_{24}$ has $v_p\to v_q$, $v_q\to v_0$. In the second case $D_{14}$ has $v_q\to v_p$, $v_p\to v_0$ and $D_{24}$ has $v_p\to v_q$, $v_p\to v_0$, $v_0\to v_q$. All are acyclic.

\section{Planar sections}\label{sec:sections}

A \emph{section} is a graph $B$ drawn in a closed disc with four vertices $a,b,c,d$ on the boundary in this cyclic order, called terminals, such that $I=V(B)-\{a,b,c,d\}$ is nonempty and connected, every vertex of $I$ has degree at least $4$, and
\begin{equation}\tag{$*$}\label{eq:star}
\text{for every $X\subseteq V(B)$ with $\abs X\le3$, every component of $B-X$ contains a terminal.}
\end{equation}
Taking three terminals for $X$ shows that every terminal has a neighbour in $I$. Hence $ac$ and $bd$ are not edges: $I$ is connected and joins the other two terminals inside the disc.

For $s\in\{a,c\}$ let $n^s_1,\dots,n^s_m$ be the neighbours of $s$ in $I$, in rotational order from the side of $b$ to the side of $d$.

\begin{lemma}[sections]\label{lem:sections}
There are a linear order $O_{st}$ for each pair of terminals, in which one direction is called the side of $s$ and the other the side of $t$, and neighbours $p_s(w)$ of every $w\in I$ for $s\in\{a,b,c,d\}$, such that:
\begin{enumerate}[label=(E\arabic*)]
\item\label{e1} $p_s(w)$ lies on the side of $s$ from $w$ in $O_{st}$ for every $t\ne s$, and the only terminal that $p_s(w)$ can be is $s$.
\item\label{e2} In $O_{ac}$ all of $I$ lies between $a$ and $c$, and in $O_{bd}$ between $b$ and $d$.
\item\label{e3} Let $\{s,s'\}=\{a,c\}$. Then $n^s_1$ lies on the side of $b$ from every other $n^s_i$ in $O_{bs'}$, and $n^s_m$ lies on the side of $d$ from every other $n^s_i$ in $O_{ds'}$. If $m\ge2$, $n^s_1$ lies on the side of $b$ from $n^s_m$ in $O_{bd}$.
\end{enumerate}
\end{lemma}

The proof builds $B$ in levels from $\{a,b\}$ to $\{c,d\}$. A level decomposition of $4$-connected planar graphs is also the basis of the linear-time algorithm for four independent spanning trees in~\cite{mnnt}. Draw $a$ at the bottom left, $b$ at the bottom right, $c$ at the top right, $d$ at the top left, and add the outer cycle $abcd$, where an edge of this cycle that is already in $B$ is drawn on the boundary. At each time $V(B)=L\cup U$ with $a,b\in L$ and $c,d\in U$. Both $B[L]$ and $H=B[U]$ are $2$-connected or a single edge ($ab$, or $cd$). Then $L$ lies in the outer face of $H$. Let $Q=(d=q_0,q_1,\dots,q_h=c)$ be the outer cycle of $H$ without the edge $cd$. All neighbours in $L$ of vertices of $U\cap I$ lead from $Q$. Let $l(q)$ be the number of neighbours of $q\in Q\cap I$ in $L$. We start with $L=\{a,b\}$. Then $H$ is $2$-connected: if $z$ were a cut vertex, a component of $H-z$ without $c$ and $d$ would be separated by $\{z,a,b\}$, against \eqref{eq:star}.

\begin{claim}\label{cl:step}
If $U\ne\{c,d\}$, there is a subpath $S$ of $Q-\{c,d\}$ such that $H-S$ is $2$-connected or the edge $cd$, $B[L\cup S]$ is $2$-connected, and one of the following holds.
\begin{itemize}
\item \emph{(one)} $S$ is a single vertex with $l\ge2$ and at least two neighbours in $U$.
\item \emph{(down)} Every vertex of $S$ has $l\ge2$ and degree $2$ in $H$.
\item \emph{(up)} $\abs S\ge2$, $S$ is an induced path, its two ends have $l=1$ with distinct neighbours in $L$, and its inner vertices have $l=0$.
\end{itemize}
\end{claim}

In the case (up) every vertex of $S$ has at least two neighbours in $U-S$, since degrees are at least $4$.

\begin{proof}
$B[L\cup S]$ is $2$-connected in all cases. Consider a pair $\{y,z\}$ that separates $H$. There is a closed curve that meets $H$ only in $y$ and $z$ and passes through two faces. By \eqref{eq:star} a component without $c$ and $d$ must have a neighbour in $L$, so one of the faces is the outer one, and $y,z\in Q$. So $y$ and $z$ share an inner face or an edge, and they cut off a region $R(y,z)$ on the side away from the edge $cd$, with interior $K(y,z)\ne\emptyset$.

\emph{Case 0: no pair separates $H$.} Put $M=Q-\{c,d\}$, $K=U\cap I$. For $q\in M$, $H-q$ is $2$-connected or an edge.

\emph{Case 1: some pair separates $H$.} Take a pair $\{q_i,q_j\}$, $i<j$, whose region is minimal under inclusion, and put $K=K(q_i,q_j)$, $M=\{q_{i+1},\dots,q_{j-1}\}$. By \eqref{eq:star}, $K$ has a neighbour in $L$, so $M\ne\emptyset$. Suppose that $H-q$ is not $2$-connected for some $q\in M$. Then some $\{q,z\}$ separates $H$. By minimality $z$ lies outside the segment from $q_i$ to $q_j$. A curve from $q$ to $z$ through an inner face crosses the curve from $q_i$ to $q_j$, so all four vertices lie on one inner face $F$. If $q_i$ and $q$ are not consecutive on $Q$, $\{q_i,q\}$ separates $H$ with a smaller region. If they are consecutive but the edge $q_iq$ is not on $F$, the part between this edge and $F$ is separated by $\{q_i,q\}$, against \eqref{eq:star}. The same holds for $q$ and $q_j$. So $q$ is the only vertex of $M$, both its edges in $Q$ lie on $F$, its degree in $H$ is $2$, and $K=\{q\}$.

\emph{Case 1a: $K$ is not a single vertex of degree $2$ in $H$.} Then $H-q$ is $2$-connected for all $q\in M$.

\emph{Cases 0 and 1a.} If $l(q)\ge2$ for some $q\in M$, take $S=\{q\}$. Otherwise $l\le1$ on $M$. By \eqref{eq:star} the set $K$ has at least two distinct neighbours in $L$, since a single one, together with $q_i$ and $q_j$ (or $c$ and $d$ in Case~0), would separate $K$. So there are two vertices of $M$ with $l=1$, consecutive among those with $l=1$, whose neighbours in $L$ are distinct. Let $S$ be the segment of $Q$ between them, both included. A chord of $S$ would give a separating pair with a smaller region (any pair in Case~0), so $S$ is induced. Suppose $H-S$ is not $2$-connected and not an edge. Then there is a vertex $z$ (or no vertex, if $H-S$ is disconnected) such that $H-S-z$ has a component $K'$ without $c$ and $d$. Suppose first that $K'$ contains no vertex of $Q$. Let $s$ and $s'$ be the first and the last neighbour of $K'$ on $S$. If $s=s'$, then $K'$ has no neighbours except $z$ and $s$, against \eqref{eq:star}. Otherwise take a closed curve from $s$ through $K'$ to $s'$ and back along $S$, and let $J$ consist of $K'$, the inner vertices of $S$ between $s$ and $s'$, and all vertices of $H$ inside the curve. The component with $c$ and $d$ lies outside, so $J$ has no neighbours except $z,s,s'$, against \eqref{eq:star}. Suppose now that $K'$ contains a vertex of $Q$. Then $z\in Q$, and for the neighbour $s$ of $K'$ on $S$ that is farthest from $K'$ along $Q$, the pair $\{z,s\}$ separates $H$. But $s\in M$, which is excluded.

\emph{Case 1b: every minimal region is a single vertex of degree $2$ in $H$.} For such a vertex $q$ with inner face $F$ let $z_0,\dots,z_p$ be the vertices of $F\cap Q$ in the order of $Q$, $p\ge2$. Choose $q$ such that the segment from $z_0$ to $z_p$ is minimal under inclusion. Since $p\ge2$, no pair $\{z_t,z_{t+1}\}$ is $\{c,d\}$. Suppose $z_t$ and $z_{t+1}$ are not consecutive on $Q$, or their edge of $Q$ is not on $F$. By \eqref{eq:star} the part between them contains vertices of $Q$, so $\{z_t,z_{t+1}\}$ separates $H$, and its region contains a minimal region, which is a vertex $q'$ of degree $2$. The face of $q'$ lies in this region and gives a shorter segment, a contradiction. So $z_0,\dots,z_p$ is a subpath of $Q$ along $F$, and $S=\{z_1,\dots,z_{p-1}\}$ consists of vertices of degree $2$ in $H$. They have $l\ge2$. If $F$ contains the edge $cd$, $H$ is the cycle $F$ and $H-S$ is this edge. Otherwise let $w$ be a cut vertex of $H-S$. It separates $z_0$ from $z_p$, since $H$ has no cut vertex and $S$ is a path from $z_0$ to $z_p$. So $w$ lies on $F$ and on $Q$, and $w\notin S\cup\{z_0,z_p\}$, which is impossible.
\end{proof}

\paragraph{Levels and orders.} Let $\lev$ be $0$ on $a$ and $b$, then count the sets $S$ in the order in which they are moved to $L$, and let $c$ and $d$ have the last level. Build an order $g$ from the bottom, starting with $a<b$. In the case (up), $S=v_1\dots v_k$ from left to right, insert $v_1<\dots<v_k$ directly after the neighbour $x$ of $v_1$ in $L$. In the cases (one) and (down), insert each $v\in S$ strictly between its leftmost and its rightmost neighbour in $L$. Build an order $f$ from the top, starting with $d<c$. In the case (down), insert $S$ from left to right directly after the leftmost neighbour of its left end in $U-S$. In the cases (one) and (up), insert each $v\in S$ strictly between its leftmost and its rightmost neighbour in $U-S$.

\begin{claim}\label{cl:contour}
At all times $g$ increases from left to right along the contour of $B[L]$ from $a$ to $b$, and $f$ increases along the contour $Q$ of $B[U]$ from $d$ to $c$.
\end{claim}

\begin{proof}
Let $v$ be left of $v'$ in $S$. By planarity no neighbour of $v$ in $L$ is to the right of a neighbour of $v'$ in $L$. In the cases (one) and (down) this gives $g(v)<g(v')$, and the new contour enters $S$ at the leftmost neighbour of the first vertex and leaves it at the rightmost neighbour of the last one. In the case (up) the neighbour $x$ of $v_1$ is left of the neighbour $y$ of $v_k$, and $S$ is placed between them. The statement for $f$ is the same from the other side.
\end{proof}

\paragraph{Pointers.} $p_a(v)$ and $p_b(v)$ are the vertices with the smallest and the largest $g$ among the neighbours of $v$ in $L$ or, in the case (up), among the neighbours of $v$ in $L\cup S$. $p_d(v)$ and $p_c(v)$ are the vertices with the smallest and the largest $f$ among the neighbours of $v$ in $U-S$ or, in the case (down), among the neighbours of $v$ in $U$. The six orders are given by the keys in Table~\ref{tab:orders}, compared lexicographically, and the first named terminal is on the side of the larger key. Put $c$ and $d$ anywhere in $g$, $a$ and $b$ anywhere in $f$, and break ties between $a$ and $b$ and between $c$ and $d$ arbitrarily: no condition compares them there.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Order & (one), (up) & (down)\\
\midrule
$O_{ab}$ & $-g$ & $-g$\\
$O_{cd}$ & $f$ & $f$\\
$O_{ac}$ & $(-\lev,-g)$ & $(-\lev,-f)$\\
$O_{ad}$ & $(-\lev,-g)$ & $(-\lev,f)$\\
$O_{bc}$ & $(-\lev,g)$ & $(-\lev,-f)$\\
$O_{bd}$ & $(-\lev,g)$ & $(-\lev,f)$\\
\bottomrule
\end{tabular}
\caption{The keys of the six orders of a section, for a vertex on a level of the given type.}\label{tab:orders}
\end{table}

\begin{proof}[Proof of Lemma~\ref{lem:sections}]
\emph{\ref{e1}.} $p_a$ and $p_b$ lie on the same or a lower level, $p_c$ and $p_d$ on the same or a higher one. On a level of type (up) only $p_a$ and $p_b$ stay in the level, and they follow $g$. On a level of type (down) only $p_c$ and $p_d$ stay in the level, and they follow $f$. Each of the twelve conditions follows from the table. Since $b$ is the maximum of $g$ and $a$ its minimum, $p_a\ne b$ and $p_b\ne a$. The same holds for $c$ and $d$ with $f$. \emph{\ref{e2}} holds since $a$ and $b$ have the lowest level and $c$ and $d$ the highest.

\emph{\ref{e3} for $s=c$.} The neighbour of $c$ on $Q$ is always the first remaining $n^c_i$, so the $n^c_i$ are moved to $L$ in the order of their index. Two of them are never moved together: in the case (down) only the last vertex of $S$ can be adjacent to $c$, as degrees in $H$ are $2$. In the case (up), if $n^c_i$ and $n^c_{i+1}$ were both in $S$, the part between $n^c_{i+1}$, $c$ and $Q$ would be separated by $n^c_{i+1}$, $c$ and one vertex of $L$, against \eqref{eq:star}. So $\lev(n^c_1)<\dots<\lev(n^c_m)$. This gives the claims for $O_{bd}$ and $O_{ad}$. After $n^c_1$ has been moved, $c$ is not a cut vertex of $H$, so the edge $n^c_1c$ separates all vertices of later levels from the contour to the right of $n^c_1$. So they are inserted to the left of $n^c_1$ in $g$, and $n^c_1$ is on the side of $b$ in $O_{ab}$.

\emph{\ref{e3} for $s=a$.} If $n^a_i$ has been moved to $L$, so have all $n^a_j$ with $j<i$. Otherwise $n^a_j$ would lie inside a cycle of $B[L]$ through the edges $ab$ and $an^a_i$, but $U$ lies in the outer face of $B[L]$. Two of them are never moved together: in the case (up) the ends of $S$ have distinct neighbours in $L$, and in the case (down) the left one of two consecutive vertices adjacent to $a$ would have $l=1$. So $\lev(n^a_1)<\dots<\lev(n^a_m)$, which gives the claims for $O_{bd}$ and $O_{bc}$. Since $a$ is not a cut vertex of $B[L]$ at any time, all vertices of lower level are inserted into $f$ after $n^a_m$ and to the right of the edge $an^a_m$, so $f(n^a_m)$ is the smallest among them, and $n^a_m$ is on the side of $d$ in $O_{cd}$.
\end{proof}

Renaming the terminals of a section only renames the orders and pointers. So one solution of Lemma~\ref{lem:sections} can be fixed per section, before the two passes, and used with any naming of $\{a,c\}$ and of $\{b,d\}$.

\section{Chains}\label{sec:chains}

Let $H_i=v_0B_1v_1\dots B_mv_m$ be an up chain. For a $2$-connected $B_j$, the graph induced by $V(B_j)\cup\{x_j,y_j\}$ without the edges $x_jy_j$ and $v_0v_m$ is a section with the terminals $v_{j-1},x_j,v_j,y_j$. Indeed all neighbours of $I_j$ lie in this graph, and a component of $B-X$ without a terminal would be a component of $G-X$. So \eqref{eq:star} and the degree condition follow from $4$-connectivity. Let $b_j,d_j$ be $x_j,y_j$, named such that $f(b_j)<f(d_j)$. Use Lemma~\ref{lem:sections} with $(a,b,c,d)=(v_{j-1},b_j,v_j,d_j)$ and the pointers $p_1,p_2,p_3,p_4=p_a,p_c,p_b,p_d$ for the free vertices of $I_j$.

\paragraph{The pass for $f$.} Insert $I_j$ directly after $b_j$, in the order $O_{bd}$ with the side of $b$ first. After all blocks, insert each free vertex $v_j$, $1\le j<m$, between its pointers $p_3$ and $p_4$, which are chosen next.

\paragraph{Cut vertices.} Let $v=v_j$ be free. Let $P$ and $N$ be the sets of neighbours of $v$ in $B_j$ and in $B_{j+1}$, and $Y$ the set of its higher neighbours. Then $\abs P+\abs N+\abs Y\ge4$. If $\abs P\ge2$, then $B_j$ is $2$-connected and $P=\{n_1,\dots,n_h\}$ is the list $n^c$ of its section. If $\abs N\ge2$, then $B_{j+1}$ is $2$-connected and $N=\{n'_1,\dots,n'_{h'}\}$ is the list $n^a$ of its section. By \ref{e3}, $f(n_1)<f(n_h)$ and $f(n'_1)<f(n'_{h'})$.
\begin{itemize}
\item $\abs Y\ge2$: $p_3$ and $p_4$ are in $Y$, $p_1\in P$, $p_2\in N$.
\item $Y=\{z\}$: one of $P$ and $N$ has two elements, say $P$. If $f(n_1)<f(z)$, put $p_3=n_1$ and $p_4=z$. Otherwise $f(z)<f(n_1)<f(n_h)$; put $p_3=z$ and $p_4=n_h$.
\item $Y=\emptyset$ and $\abs P,\abs N\ge2$: if $f(n_1)<f(n'_{h'})$, put $p_3=n_1$ and $p_4=n'_{h'}$. Otherwise $f(n'_1)<f(n'_{h'})<f(n_1)<f(n_h)$; put $p_3=n'_1$ and $p_4=n_h$.
\item $Y=\emptyset$ and one of them, say $P$, has at least three elements: $p_3=n_1$, $p_4=n_h$.
\end{itemize}
In each case $p_1$ is another element of $P$ and $p_2$ another element of $N$, and the rule for $N$ is the same as for $P$.

\paragraph{The pass for $g$.} If $g(v_0)<g(v_m)$ or $v_0=v_m=r$, insert $I_1,v_1,I_2,v_2,\dots,I_m$ directly after $v_0$, where $I_j$ has the order $O_{ac}$ with the side of $a$ first. If $g(v_0)>g(v_m)$, reverse the chain and exchange $p_1$ and $p_2$. This changes neither $f$ nor the choice of $p_3$ and $p_4$.

\begin{lemma}\label{lem:chain}
The level of $H_i$ satisfies the conditions of Lemma~\ref{lem:levels}.
\end{lemma}

\begin{proof}
Conditions (1) and (2) hold by construction, with \ref{e1} and \ref{e2}; no vertex of $I_j$ has $p_3$ or $p_4$ equal to a vertex of the chain outside $I_j$. For condition (3) consider $D_{1b}$ with $b\in\{3,4\}$. Give $I_j$ the position $j-1/2$ and $v_j$ the position $j$. The arcs $w\to p_1(w)$ never increase the position. The arcs $p_b(w)\to w$ with $w\in I_j$ stay in $I_j$. An arc $p_b(v_j)\to v_j$ increases the position only if $p_b(v_j)\in I_j$, from $j-1/2$ to $j$. Suppose there is a directed cycle. If its position is constant, it lies in one $I_j$, against \ref{e1}. Otherwise take an arc $q\to v_j$ of the cycle that increases the position, with $j$ maximal. The only arc of the level that leaves $v_j$ leads to $p_1(v_j)\in I_j$. From a position below $j-1/2$ the position can increase only at a vertex $v_{j'}$ with $j'<j$, and the arc that leaves $v_{j'}$ leads down again, so the cycle cannot come back to $I_j$ from below. So the cycle consists of $v_j$ and a directed path in $I_j$ from $p_1(v_j)$ to $q$. Its arcs all go towards the side of $a$ in the order $O_{ab}$ ($b=3$) or $O_{ad}$ ($b=4$) of the section. But $q$ is $n_1$ or $n_h$, respectively, and by \ref{e3} it lies on the side of $b$ (of $d$) from $p_1(v_j)$, a contradiction. For $D_{2b}$ reverse the chain: the argument is the same with the section of $B_{j+1}$ and $s=a$.
\end{proof}

If all blocks are edges, the chain is a path and this is the rule of the case $\abs Y\ge2$. $H_1$ is the case $v_0=v_m=r$. Exchange $(p_1,p_2,g,\text{lower})$ with $(p_3,p_4,f,\text{higher})$ for down chains and $H_t$. The conditions of a down chain are those of an up chain under this exchange, except that $x_j$ and $y_j$ are never $r$, which is a special case. For a down chain the pass for $f$ uses only $f$, and the pass for $g$ uses only $g$ and the solutions of Lemma~\ref{lem:sections}.

\begin{proof}[Proof of Theorem~\ref{thm:complete}]
Build $f$ from the top level to the bottom, then $g$ from the bottom to the top, with the rules of Sections~\ref{sec:levels} and~\ref{sec:chains}. Each rule for $f$ uses only $f$ on higher levels. By Lemma~\ref{lem:chain} and the rules of Section~\ref{sec:levels}, the conditions of Lemma~\ref{lem:levels} hold. Lemma~\ref{lem:pointers} gives the certificate.
\end{proof}

\section{Lean and scripts}\label{sec:lean}

The Lean files (Lean~4 with Mathlib) prove Theorems~\ref{thm:main}, \ref{thm:trees} and~\ref{thm:complete} for finite graphs. They use only the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. The one premise is the chain decomposition theorem of~\cite{cly}, in the following form: every $4$-connected graph has a nonseparating chain decomposition rooted at any given vertex. The first edge of the decomposition is not prescribed. An edge between the two ends of a chain may be present in the graph and is not part of the chain. The soundness of the scheme does not use the premise.

The main statements are the following.
\begin{itemize}
\item \lean{certifies\_four}: Theorem~\ref{thm:main} with $O(\log n)$ bits. One check, chosen before the graph and before the exponent $c$, works for all connected graphs with $n$ vertices and distinct identifiers of size at most $n^c$. The constant in the size depends only on $c$.
\item \lean{certifies\_four\_exact}: Theorem~\ref{thm:main} with words of exactly $24\ceil{\log n}+4\ceil{\log N}$ bits, for identifiers below $N$. This check depends on $n$ and $N$.
\item \lean{exists\_trees}: Theorem~\ref{thm:trees}. Each tree is given by the parent of every vertex.
\item \lean{hasDecomposition\_of\_chains} and \lean{rootedCert\_of\_decomposition}: Theorem~\ref{thm:complete}. The first one leads from the definitions of~\cite{cly} to levels with ordered sections, and the second one from there to a rooted certificate.
\end{itemize}
The steps are proved in the following statements.
\begin{itemize}
\item \lean{Scheme.sound}: Lemma~\ref{lem:sound} for the verifier of Section~\ref{sec:scheme}, for every $k\ge2$.
\item \lean{Scheme.complete}: in a $k$-connected graph with rooted certificates with numbers below $n$ at $k$ distinct roots, labels exist that every vertex accepts.
\item \lean{card\_label\_four}: for $k=4$ there are $N^4\cdot n^{24}$ labels, for identifiers below $N$ and numbers below $n$.
\item \lean{rootedCert\_of\_acyclic} and \lean{rootedCert\_of\_levels}: Lemma~\ref{lem:pointers}, and Lemma~\ref{lem:levels} together with Lemma~\ref{lem:pointers}.
\item \lean{section\_lemma}: Lemma~\ref{lem:sections}, in the form that is used in Section~\ref{sec:chains}. Of \ref{e3} it contains the statements on the first and the last of the neighbours $n^s_i$.
\item \lean{Chain.up\_ok} and \lean{Chain.down\_ok}: the construction along chains of Section~\ref{sec:chains}. The rules for elementary levels and triangles are \lean{single\_ok} and \lean{triangle\_ok}, and \lean{cert\_of\_levels} contains the two passes.
\end{itemize}
The Lean proof of Lemma~\ref{lem:sections} differs from the one in Section~\ref{sec:sections}. It does not use faces. Let $B'$ be the section together with the cycle $abcd$ and a further vertex next to $a$, $b$, $c$ and $d$. The proof uses that $B'$ is planar and so has no $K_5$ minor and no $K_{3,3}$ minor, and that every nonempty set of inner vertices has at least four neighbours. In each step a minimal set $S$ is moved from $U$ to $L$ such that $B[L\cup S]$ and $B[U-S]$ stay $2$-connected or a single edge. Menger's theorem for two paths and the absence of a $K_5$ minor show that $S$ is a single vertex or a path, and the absence of a $K_{3,3}$ minor gives~\ref{e3}.

The definitions can be satisfied: \lean{octahedron\_chains} gives a nonseparating chain decomposition of the octahedron, and \lean{octahedron\_section} a planar section in it.

Three scripts test the constructions. The first one builds random sections, picks a random admissible set $S$ at every step, and asserts the existence of $S$ and \ref{e1} to \ref{e3}. The second one builds random up chains from sections and edges, with cut vertices of every type of Section~\ref{sec:chains}, and asserts conditions (2) and (3) of Lemma~\ref{lem:levels}. The third one checks with a SAT solver that rooted certificates exist at every vertex of every $4$-connected graph with at most $8$ vertices (414 graphs, 3276 pairs of graph and root), and tests the soundness of rooted certificates on all other connected graphs with $5$ to $8$ vertices. The Lean files and the scripts are available at \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/four-connectivity-certification}.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. Claude Opus 5.5 and Claude Opus 5.6 (Anthropic) were used throughout this research: to explore approaches, to develop and check proofs, to write the Lean files and the check scripts, and to draft the text.

\end{document}